\documentclass[11pt,letterpaper,reqno,oneside]{amsart}
\usepackage[margin=1in,top=1.03in,bottom=1.02in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,tikz,booktabs}
\usepackage[hyperfootnotes=false,colorlinks=true,allcolors=teal!72!black]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={The seventh Busemann--Petty problem and the icosidodecahedron},
 pdfsubject={Busemann--Hausdorff area of the unit sphere in a normed space},
 pdfkeywords={Busemann--Petty problems, Busemann--Hausdorff area, icosidodecahedron,
 intersection bodies, local minimality, Banach--Mazur distance}}
\newtheorem{theorem}{Theorem}
\newtheorem*{question}{Open question}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem*{remark}{Remark}\theoremstyle{plain}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{B^n}
\newcommand{\Sph}{S^{n-1}}
\newcommand{\area}{\mathcal A}
\newcommand{\dprob}{\,d\sigma}
\newcommand{\dw}{\,d\omega}
\newcommand{\vp}{\varphi}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\Rad}{\mathcal R}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ve}{\varepsilon}
\newcommand{\ds}{\,ds}
\newcommand{\dz}{\,dz}
\newcommand{\dx}{\,dx}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\p}{\partial}
\newcommand{\grad}{\nabla}
\newcommand{\calT}{\mathcal T}
\newcommand{\calP}{\mathcal P}
\newcommand{\U}{\mathcal U}
\makeatletter
\def\@setdate{\@date\@addpunct.}
\makeatother
\title[The seventh Busemann--Petty problem]{The seventh Busemann--Petty problem\\ and the icosidodecahedron}
\date{23 December 2026}
\subjclass[2020]{Primary 52A40, Secondary 52A21, 52A38, 52B10}
\keywords{Busemann--Petty problems, Busemann--Hausdorff area, icosidodecahedron, intersection bodies, local minimality, Banach--Mazur distance}
\thanks{\textbf{Origin and curation.} OpenAI's ChatGPT generated the arguments, exposition and figures in response to questions by Andriy Prymak. Andriy Prymak is the curator of this extended note and claims no authorship of it.}
\thanks{\textbf{Human verification.} Andriy Prymak has verified Theorem~1 and its proof. No human verification is claimed for the remaining results.}

\begin{document}
\begin{abstract}
Busemann and Petty asked which normed space of a given dimension has the smallest Busemann--Hausdorff area of its unit sphere. In dimension three the icosidodecahedron gives a smaller area than the Euclidean ball, disproving a conjecture of Martini and Mustafaev. We prove that the icosidodecahedron is a strict local minimizer up to linear maps, with a sharp quadratic remainder in the Banach--Mazur distance. Even among smooth bodies of revolution the three-dimensional ball fails to be a local minimizer. The negative eigenspace of the second variation consists precisely of the spherical harmonics of degree six. In every dimension at least four, ellipsoids are strict local minimizers up to linear maps.
\end{abstract}
\maketitle

\section{Introduction and main results}
Let $K$ be an origin-symmetric convex body in $\R^n$, $n\ge3$. For $u\ne0$ put
\[
 A_K(u)=|K\cap u^\perp|_{n-1},\qquad
 J(K)=\int_{\partial K}\frac{dS(x)}{A_K(\nu(x))},
\]
where $dS$ is Euclidean surface area and $\nu(x)$ is the outer unit normal, defined almost everywhere. Problem~7 of Busemann and Petty \cite[pp.~91--92]{BP} asks for a body minimizing $J(K)$.

To see the geometric meaning of $J$, let $K$ be the unit ball of a norm. The unit ball in a hyperplane parallel to the tangent plane at $x$ is a translate of $K\cap\nu(x)^\perp$. To give this ball the same area as the Euclidean unit ball in $\R^{n-1}$, one multiplies the Euclidean area element by $\kappa_{n-1}/A_K(\nu(x))$, where $\kappa_j=|B^j|_j$ and $B^j$ denotes the Euclidean unit ball. Thus the Busemann--Hausdorff area of the unit sphere is
\[
 \area(K)=\kappa_{n-1}J(K).
\]
A linear change of coordinates multiplies the area element and the area of the parallel section by the same factor. Hence $J$ is linearly invariant, and $\area(E)=n\kappa_n$ for every origin-symmetric ellipsoid $E$.

The conjecture stated by Martini and Mustafaev \cite[Conjecture~9, p.~140]{MM} asserts that $\area(K)\ge n\kappa_n$ for $n\ge3$. Our first result disproves this conjecture in dimension three.

\begin{theorem}\label{thm:poly}
For the Archimedean icosidodecahedron $P\subset\R^3$ centered at the origin,
\[
 J(P)=5-\frac{7\sqrt5}{15}=3.9565016\ldots<4=J(B^3).
\]
\end{theorem}

To our knowledge, this is the first example of a three-dimensional normed space whose unit sphere has Busemann--Hausdorff area strictly less than $4\pi$. The proof uses the areas of four regular polygons.

\begin{question}
Does $P$ minimize $J$ among all origin-symmetric convex bodies in $\R^3$?
\end{question}

In dimension three, arbitrarily small smooth perturbations of the ball can decrease $J$. We write $d_{BM}(K,L)$ for the least $\lambda$ such that $L\subset TK\subset\lambda L$ for some invertible linear map $T$.

\begin{theorem}\label{thm:near}
In dimension three there are origin-symmetric bodies of revolution with smooth boundary and positive Gauss curvature, arbitrarily close to $B^3$ in $C^\infty$, for which $J(K)<4$. In each dimension $n\ge4$, ellipsoids are strict local minimizers of $J$ modulo linear maps, in the Banach--Mazur distance.
\end{theorem}

No sufficiently small origin-symmetric perturbation of $P$ decreases $J$. This applies, in particular, to moving its vertices, rounding its edges or cutting off small pieces.

\begin{theorem}\label{thm}
There exist $c,\delta_0>0$ such that for every origin-symmetric convex body $K\subset\R^3$ with $d_{BM}(K,P)\le1+\delta_0$,
\[
 J(K)\ \ge\ J(P)+c\big(d_{BM}(K,P)-1\big)^2 .
\]
The exponent two cannot be decreased.
\end{theorem}

Thus $P$ is a strict local minimizer up to linear maps. Whether ellipsoids minimize $J$ globally in dimensions $n\ge4$ also remains open.

\subsection*{Background}
Busemann and Petty \cite[pp.~91--92]{BP} asked for the minimum of $J$ and pointed out that even in the plane the Euclidean disk fails to minimize it. They proved that $J(K)\le 2n$, with equality precisely for parallelotopes. Shcherba \cite{Sh} proved a stability version of the latter result.

In dimension three, Thompson \cite[p.~245]{T} observed that the rhombic dodecahedron gives exactly the same value $J=4$ as the ball. He asked whether ellipsoids minimize $J$ in all sufficiently large dimensions \cite[Problem~7.4.1]{T}. Mustafaev \cite[p.~2]{M} discussed the conjecture for $n>3$. The formulation in \'Alvarez Paiva and Thompson \cite[p.~39]{APT} includes $n=3$, as do those in \cite[p.~216]{MM11} and \cite[Conjecture~9]{MM}. Makeev and Nikanorova \cite[p.~21]{MN} also suggested that the Euclidean ball minimizes the same functional for $n\ge3$. They used the sum over facets in \eqref{eq:sum} below. Can, Geli\c{s}gen and Kaya \cite{CGK} gave an explicit formula for the norm whose unit ball is the icosidodecahedron.

For lower bounds see \cite{MMS,M,T93,T}. In particular, Mustafaev \cite[Proposition~5.8]{M} proved $\area(K)\ge n\kappa_n$ provided $h_K(u)A_K(u)\le |K|_n\kappa_{n-1}/\kappa_n$ for every $u\in\Sph$, where $h_K$ is the support function of $K$. Indeed, integrate the resulting bound on $1/A_K(\nu)$ and use $\int_{\partial K}h_K(\nu)\,dS=n|K|_n$. The three-dimensional counterexample in \cite[pp.~7--8]{M} concerns a stronger inequality for the volume of the polar of the intersection body. The example there is the rhombic dodecahedron.

For Holmes--Thompson area the situation is different. Holmes and Thompson \cite[Problem~7.9, p.~109]{HT} obtained $36/\pi<4\pi$ for both the rhombic dodecahedron and the cuboctahedron. For Busemann--Hausdorff area these two values are $4\pi$ and $13\pi/3$, respectively. In dimension three, \'Alvarez Paiva and Thompson \cite[Theorem~6.15 and Corollary~6.16]{APT} deduce $\area(K)>36/\pi$ from a result on Holmes--Thompson area attributed there to \'Alvarez Paiva, Ivanov and Thompson and described as unpublished. See also \cite[Theorem~4.5 and Problem~4]{AP}. We do not use this bound.

Wolansky's recent self-perimeter \cite{W} replaces the constant $\kappa_{n-1}$ in the area element by a recursively defined volume of the section. The two definitions agree in the plane and can differ in dimension three.

\subsection*{Outline of the proofs}
Theorem~\ref{thm:poly} is proved in Section~\ref{sec:poly}. In Sections~\ref{sec:smooth}--\ref{sec:uniform} we study the ball. A convenient choice of the perturbation makes the section areas linear in its parameter. The direction in which the section area is evaluated still changes, since it is determined by the normal. This change accounts for the exceptional role of degree six in dimension three. For a nonsmooth perturbation we use convexity of the intersection body to obtain a uniform one-sided estimate.

The proof of Theorem~\ref{thm} occupies Sections~\ref{geom}--\ref{sec:end}. The six central decagons contain all the edges of $P$. Rounding a single edge can change the area to first order, even if the rounding is confined to a narrow strip. The same change affects the denominator in the integral over a whole pair of opposite pentagons parallel to the decagon. We estimate the two effects together. A useful feature of the proof is that the sixty edges are grouped in two different ways, first by the decagons containing them and then by the pentagons to which they belong.

Two families also admit direct arguments beyond a small neighborhood. In Section~\ref{sec:areas} we allow enlargements inside the dodecahedron determined by the twelve pentagons. Section~\ref{cuts} treats simultaneous vertex cuts up to contact.

\section{The icosidodecahedron}\label{sec:poly}
For a polytope $P$, let $F_0$ be the linear hyperplane parallel to a facet $F$. Then
\begin{equation}\label{eq:sum}
 J(P)=\sum_F\frac{|F|_{n-1}}{|P\cap F_0|_{n-1}}.
\end{equation}
Thus we would like each facet to have a large parallel central section. For the icosidodecahedron all vertices of each such section lie on the circumsphere. Figure~\ref{fig:poly} shows the two cases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.24,line cap=round,line join=round,
 facet/.style={draw=black!62,line width=.46pt,fill=black!3},
 focus/.style={draw=orange!46!black,fill=orange!35,line width=.86pt},
 cut/.style={draw=teal!80!black,line width=1.22pt},
 dot/.style={fill=teal!80!black}]
 \begin{scope}[xshift=-3.0cm]
 \def\A{.57735027}\def\Bproj{1.32111922}\def\C{1.51152263}\def\D{1.61803399}
 \foreach \k in {0,120,240}{
  \begin{scope}[rotate=\k]
   \draw[facet,fill=black!9] (67.76124:\Bproj)--(60:\D)--(90:\C)--(120:\D)--(112.23876:\Bproj)--cycle;
   \draw[facet,fill=black!5] (90:\A)--(112.23876:\Bproj)--(150:\C)--(187.76124:\Bproj)--(210:\A)--cycle;
   \draw[facet,fill=black!1] (67.76124:\Bproj)--(112.23876:\Bproj)--(90:\A)--cycle;
   \draw[facet,fill=black!14] (112.23876:\Bproj)--(120:\D)--(150:\C)--cycle;
   \draw[facet,fill=black!14] (150:\C)--(180:\D)--(187.76124:\Bproj)--cycle;
  \end{scope}}
 \draw[focus] (90:\A)--(210:\A)--(330:\A)--cycle;
 \draw[cut] (0:\D) \foreach \k in {60,120,...,300}{--(\k:\D)} --cycle;
 \foreach \k in {0,60,...,300}{\fill[dot] (\k:\D) circle(1.34pt);}
 \node[font=\small] at (0,-1.91) {Triangle and hexagon};
 \end{scope}
 \begin{scope}[xshift=3.0cm]
 \def\A{.85065081}\def\Bproj{1.37638192}\def\D{1.61803399}
 \foreach \k in {0,72,144,216,288}{
  \begin{scope}[rotate=\k]
   \draw[facet,fill=black!8] (90:\A)--(54:\Bproj)--(72:\D)--(108:\D)--(126:\Bproj)--cycle;
   \draw[facet,fill=black!14] (36:\D)--(72:\D)--(54:\Bproj)--cycle;
   \draw[facet,fill=black!1] (18:\A)--(54:\Bproj)--(90:\A)--cycle;
  \end{scope}}
 \draw[focus] (18:\A)--(90:\A)--(162:\A)--(234:\A)--(306:\A)--cycle;
 \draw[cut] (0:\D) \foreach \k in {36,72,...,324}{--(\k:\D)} --cycle;
 \foreach \k in {0,36,...,324}{\fill[dot] (\k:\D) circle(1.34pt);}
 \node[font=\small] at (0,-1.91) {Pentagon and decagon};
 \end{scope}
\end{tikzpicture}
\caption{Two orthogonal views of $P$ along face normals, drawn to the same scale. In each view the shaded central face and the bold outline of its parallel central section are shown in true size. The sides of the hexagon are diagonals of pentagons, and those of the decagon are edges of $P$.}
\label{fig:poly}
\end{figure}
\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Put $\vp=(1+\sqrt5)/2$. Take the convex hull of the midpoints of the edges of the regular icosahedron of edge length $2$. We obtain the icosidodecahedron $P$ with $20$ equilateral triangles and $12$ regular pentagons, all of side $1$. The triangles come from the faces of the icosahedron, and the pentagons from its vertices.

Take the vertices of the icosahedron to be the cyclic permutations of $(0,\pm1,\pm\vp)$. The $30$ midpoints are the cyclic permutations of
\[
 (\pm\vp,0,0),\qquad \tfrac12(\pm1,\pm\vp^2,\pm\vp),
\]
with independent signs. They all have norm $\vp$. By symmetry it suffices to consider one face of each type. Taking scalar products with the vertices $x$ gives the following table.
\[
\begin{array}{c|c|c|c}
\text{face}&\text{normal }a&\text{values of }|\ip ax|&\#\{x:\ip ax=0\}\\ \hline
 \text{triangle}&(1,1,1)&0,1,\vp,\vp^2&6\\
 \text{pentagon}&(0,1,\vp)&0,\vp,\vp^2&10
\end{array}
\]
In both rows the smallest nonzero value exceeds $|a|/2$. Hence a unit edge cannot have endpoints strictly on opposite sides of $a^\perp$. The listed vertices in $a^\perp$ are therefore all the vertices of the section. By central symmetry and the rotation of order $3$ or $5$ about $a$, the section is a regular hexagon or decagon, respectively.

The hexagon has side $\vp$, and the decagon has side $2\vp\sin(\pi/10)=1$. A regular $m$-gon of side $s$ has area $ms^2\cot(\pi/m)/4$. Consequently,
\[
 J(P)=\frac{20}{6\vp^2}+12\,\frac{\cot(\pi/5)}{2\cot(\pi/10)}
 =\frac{10}{3\vp^2}+\frac6{\sqrt5}=5-\frac{7\sqrt5}{15}.\qedhere
\]
\end{proof}

\noindent\begin{minipage}{\linewidth}
\begin{remark}
Among the ten centrally symmetric Archimedean solids, the icosidodecahedron is the only one for which $J(K)<4$. We list the values in increasing order.
\smallskip
\begin{center}
\small
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcccr@{}}
\toprule
Solid $K$ & $p$ & $d$ & $J(K)$ & Approximation\\
\midrule
Icosidodecahedron           & 5 & $(0,1,0)$ & $5-7\sqrt5/15$                        & $3.956502$\\
Truncated icosahedron       & 5 & $(0,1,1)$ & $(22800-2552\sqrt5)/4215$              & $4.055410$\\
Truncated dodecahedron      & 5 & $(1,1,0)$ & $(356-132\sqrt5)/15$                   & $4.055935$\\
Truncated icosidodecahedron & 5 & $(1,1,1)$ & $(102729244\sqrt5-211337586)/4518751$  & $4.065722$\\
Rhombicosidodecahedron      & 5 & $(1,0,1)$ & $(54881\sqrt5-86331)/8835$              & $4.118466$\\
\addlinespace[3pt]
Rhombicuboctahedron         & 4 & $(1,0,1)$ & $(121+123\sqrt2)/69$                   & $4.274613$\\
Truncated cuboctahedron     & 4 & $(1,1,1)$ & $(16941\sqrt2-22936)/238$               & $4.294924$\\
Cuboctahedron               & 4 & $(0,1,0)$ & $13/3$                                  & $4.333333$\\
Truncated octahedron        & 4 & $(0,1,1)$ & $278/63$                                & $4.412698$\\
Truncated cube              & 4 & $(1,1,0)$ & $20\sqrt2/3-4$                          & $5.428090$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent To check a row with parameters $p$ and $d=(d_1,d_2,d_3)$, put $c=\cos(\pi/p)$ and
\[
 a_1=(1,0,0),\qquad a_2=(-c,-1/2,\sqrt{3/4-c^2}),\qquad a_3=(0,1,0).
\]
The vertices of $K$ form the orbit of the point $v$ given by $\ip{a_i}v=d_i$, $i=1,2,3$, under the group generated by the reflections in the planes $a_i^\perp$.

Facets in the same orbit give equal summands in \eqref{eq:sum}. The vertices of $K\cap F_0$ are the vertices of $K$ in $F_0$ together with the points where edges cross $F_0$. For either polygon $Q=F$ or $Q=K\cap F_0$, with vertices $x_1,\ldots,x_m$ in cyclic order, we use
\[
  2|a|\,|Q|_2=\left|\sum_{i=1}^m\ip{a}{x_i\times x_{i+1}}\right|,\qquad x_{m+1}=x_1,
\]
where $a$ is the cross product of two adjacent edge vectors of $F$. The factor $2|a|$ cancels in the ratio. Thus all computations can be done exactly in $\mathbb Q(\sqrt5)$ for $p=5$ and in $\mathbb Q(\sqrt2)$ for $p=4$.
\end{remark}
\end{minipage}\par

\section{A smooth counterexample}\label{sec:smooth}
Smoothing the polytope in Theorem~\ref{thm:poly} already gives smooth counterexamples, by continuity of $J$. To see what happens near the ball, we use a different construction. It is convenient to perturb the \emph{square} of the radial function. Indeed, by polar coordinates in the plane, the area of each section is then linear in the perturbation parameter.

Let $P_6$ denote the Legendre polynomial of degree six,
\[
 P_6(s)=\frac{231s^6-315s^4+105s^2-5}{16},
 \qquad Y(u)=P_6(u_3),\quad u\in S^2.
\]
For sufficiently small $|t|$, define $K_t$ by its radial function
\begin{equation}\label{eq:pert}
 \rho_t(u)=\max\{r\ge0:ru\in K_t\}=\sqrt{1+tY(u)}.
\end{equation}
Since $Y$ is even and $\rho_t\to1$ in $C^\infty$, these are origin-symmetric convex bodies of revolution with positive Gauss curvature. For instance, the homogeneous function $|x|^2/\rho_t(x/|x|)^2$ has positive definite Hessian away from zero for small $|t|$.

\begin{proposition}\label{prop:smooth}
For the bodies in \eqref{eq:pert},
\[
 J(K_t)=4-\frac{231}{832}t^2+O(t^3).
\]
\end{proposition}

\begin{proof}
If $w\in S^2$, the third coordinate on the great circle perpendicular to $w$ can be written as $\sqrt{1-w_3^2}\cos\theta$. Thus
\begin{equation}\label{eq:mean}
 \frac{A_{K_t}(w)}{\pi}
 =1+\frac{t}{2\pi}\int_0^{2\pi} P_6\big(\sqrt{1-w_3^2}\cos\theta\big)\,d\theta
 =1-\frac{5t}{16}Y(w).
\end{equation}
The last equality follows by substitution, since the averages of $\cos^2\theta$, $\cos^4\theta$ and $\cos^6\theta$ are $1/2$, $3/8$ and $5/16$, respectively.

Here is the point of the example. At $\rho_t(u)u$ we have to evaluate \eqref{eq:mean} in the \emph{normal} direction. The displacement of the normal from $u$ has order $t$ and affects the answer in precisely the order we need. With $\nabla$ the spherical gradient, $d\omega$ the usual area element on $S^2$ and $v=\nabla\log\rho_t$, we have
\begin{align*}
 \nu&=\frac{u-v}{\sqrt{1+|v|^2}}=u-\tfrac t2\nabla Y+O(t^2),\\
 \frac{dS}{d\omega}&=\rho_t^2\sqrt{1+|v|^2}
       =1+tY+\tfrac{t^2}8|\nabla Y|^2+O(t^3),\\
 \frac{A_{K_t}(\nu)}{\pi}
   &=1-\tfrac{5t}{16}Y+\tfrac{5t^2}{32}|\nabla Y|^2+O(t^3).
\end{align*}
All remainders are uniform in $u$. Dividing the last two expansions gives
\[
 J(K_t)=\frac1\pi\int_{S^2}\left(1+\frac{21t}{16}Y+
 t^2\left(\frac{105}{256}Y^2-\frac{|\nabla Y|^2}{32}\right)\right)\dw+O(t^3).
\]
The spherical averages of $Y$, $Y^2$ and $|\nabla Y|^2$ are $0$, $1/13$ and $42/13$, respectively, by integration of $P_6$, $P_6^2$ and $(1-s^2)(P_6')^2$ over $[0,1]$. Hence the coefficient of $t^2$ is $4(105/256-42/32)/13=-231/832$.
\end{proof}

\section{Why degree six?}\label{sec:harm}
Alfonseca, Nazarov, Ryabogin and Yaskin \cite{ANRY} used the spherical Radon transform to solve Problems~5 and~8 locally. For Problem~7 we also need to account for the change of normal. We now compute the second variation in all dimensions.

Let $d=n-1$ and let $\sigma$ be the rotation invariant probability measure on $\Sph$. All $L^2$ norms below are taken with respect to $\sigma$. Denote by $\Rad f(u)$ the average of $f$ over $\Sph\cap u^\perp$. Write
\[
 f=\rho_K^d-1,\qquad g=\Rad f,\qquad
 v=\nabla\log\rho_K=\frac{\nabla f}{d(1+f)} .
\]
Then $A_K/\kappa_d=1+g$. As in Section~\ref{sec:smooth}, the normal to $\partial K$ at $\rho_K(u)u$ is parallel to $u-v$. Extending the reciprocal of the normalized section function by positive homogeneity, we obtain the exact formula
\begin{equation}\label{eq:H}
 H(x)=\frac{|x|}{1+g(x/|x|)},\qquad
 \frac{J(K)}{J(\B)}=\int_{\Sph}(1+f)H(u-v)\dprob(u).
\end{equation}
Here $H=\kappa_d H_K$, where for any origin-symmetric convex body $C$ we put
\[
 H_C(x)=|x|/A_C(x)\quad(x\ne0),\qquad H_C(0)=0 .
\]
This is the gauge of the intersection body of $C$, hence a norm by Busemann's theorem \cite{B}. We use $H_C$ without the factor $\kappa_d$ in the proof of Theorem~\ref{thm}.

For a fixed smooth even $F$, let $f=tF$ with $|t|$ small. In \eqref{eq:H} we have $|u-v|=1+|v|^2/2+O(t^4)$ and $g((u-v)/|u-v|)=g(u)-\ip{\nabla g}v+O(t^3)$. Since $\int(f-g)\dprob=0$, we get
\begin{equation}\label{eq:Q}
 \frac{J(K)}{J(\B)}=1+Q(f)+O_F(t^3),\qquad
 Q(f)=\int_{\Sph}\left(\frac{|\nabla f|^2}{2d^2}+
 \frac{\ip{\nabla f}{\nabla g}}d+g^2-fg\right)\dprob .
\end{equation}

Let $f_k$ denote the spherical harmonic component of $f$ of degree $k$. We use the standard formulas (see, e.g., \cite[\S9]{ANRY} and \cite[Appendix~A]{MSY})
\[
 -\Delta f_k=\lambda_k f_k,\quad \lambda_k=k(k+n-2),\qquad
 \Rad f_k=r_k f_k,\quad
 r_{2j}=(-1)^j\prod_{i=0}^{j-1}\frac{2i+1}{d+2i}.
\]
Here $r_0=1$ and $r_k=0$ for odd $k$. One quick way to check the multiplier is to apply $\Rad$ to the harmonic $(u_1+\mathrm i u_2)^{2j}$ and evaluate at the first coordinate vector. This gives $(-1)^j$ times the $2j$-th moment of one coordinate on $S^{d-1}$, as in the product above.

By orthogonality and integration by parts, with $b_k=dr_k$,
\begin{equation}\label{eq:spec}
 d^2 Q(f)=\sum_{k\ \mathrm{even}}\left[\lambda_k(1/2+b_k)+b_k^2-db_k\right]\norm{f_k}_2^2 .
\end{equation}
The coefficients for $k=0,2$ vanish, as expected from linear invariance. For $k\ge4$ and $b_k>0$ the bracket is at least $\lambda_k/2$, since $\lambda_k>d$. Among the remaining degrees the largest $|b_k|$ occurs at $k=6$. For $n\ge4$,
\[
 |b_k|\le |b_6|=\frac{15}{(n+1)(n+3)}\le\frac37
 \quad (k\ge6,\ b_k<0).
\]
Thus the bracket is at least $\lambda_k/14$. For $n=3$ we have $b_6=-5/8$, giving a contribution $-(231/256)\norm{f_6}_2^2$ to $Q$. For $k\ge10$, $|b_k|\le|b_{10}|=63/128<1/2$. The bracket is then at least $\lambda_k/128$.

Hence the negative eigenspace in dimension three is precisely the $13$-dimensional space of spherical harmonics of degree six. One can even retain the symmetries of the polyhedral example. If $W$ is the vertex set of a regular icosahedron inscribed in $S^2$, replace $Y$ in \eqref{eq:pert} by $\sum_{w\in W}P_6(\ip uw)$. This is a nonzero harmonic of degree six, since its value at any vertex is $2+10P_6(1/\sqrt5)=132/25$.

\section{Perturbations without smoothness assumptions}\label{sec:uniform}
The expansion in \eqref{eq:Q} is for a fixed smooth perturbation. To prove local minimality we need a uniform bound for the remainder. Even for a polytope very close to the ball, the normal is constant on each facet. Thus many points in the integral \eqref{eq:H} may be sent to the same direction. We first move only part of the way from the radius to the normal. Convexity of $H$ will take care of the rest.

\begin{lemma}\label{lem:uniform}
For fixed $n\ge3$, as $\norm f_\infty\to0$ through smooth origin-symmetric convex bodies,
\[
 \frac{J(K)}{J(\B)}\ge 1+Q(f)-o(1)E^2,\qquad
 E^2=\norm f_{H^1}^2=\int_{\Sph}(f^2+|\nabla f|^2)\dprob .
\]
\end{lemma}

\begin{proof}
The function $p=1/\rho_K$ is the support function of the polar body $K^\circ$. Since $p(u)u+\nabla p(u)\in K^\circ$ and $K^\circ$ lies between two balls of radii tending to one, we have $\norm{\nabla p}_\infty=o(1)$. Consequently $\norm v_\infty=o(1)$ and $\norm v_2=O(E)$. Also $\nabla^2p\ge-p\,\id$ on the sphere, so
\[
 \nabla v=-\nabla^2\log p\le\id+v\otimes v .
\]

\emph{Moving part of the way.} Fix $0<a<1$. For $0\le s\le a$ put
\[
 N_s(u)=\frac{u-sv}{|u-sv|}.
\]
We claim that $\norm{\psi\circ N_s}_2\le C_{n,a}\norm\psi_2$. Indeed, for a tangent vector $w$ put $\alpha=\ip vw$. Since $w+s\alpha u$ is perpendicular to $N_s(u)$, differentiation gives
\[
 |u-sv|\ip{DN_s(w)}{w+s\alpha u}
 =|w|^2-s\ip{(\nabla_w v)}w+s^2\alpha^2
 \ge (1-s)(|w|^2-s\alpha^2).
\]
Here the Euclidean derivative of $v$ in direction $w$ is $\nabla_w v-\alpha u$. Thus all singular values of $DN_s$ are bounded below by a positive constant depending on $a$. Each $N_s$ is a local diffeomorphism and hence a covering map. Its degree is one by the homotopy to $N_0$, so it is a diffeomorphism. Change of variables proves the claim.

\emph{The section term.} Write $H(x)=|x|+L(x)$. On the sphere, its correction term has Euclidean gradient
\[
 DL(u)=-\frac{g(u)}{1+g(u)}u-\frac{\nabla g(u)}{(1+g(u))^2}.
\]
We claim that
\begin{equation}\label{eq:small}
 \sup_{0\le s\le a}\norm{DL\circ N_s-DL}_2=o(E).
\end{equation}
Indeed, $r_k\to0$ as $k\to\infty$, so $\Rad$ is compact on $H^1$ by harmonic truncation. Thus $g/E$ ranges in a relatively compact set in $H^1$ when $E>0$. Since $\norm g_\infty\le\norm f_\infty$, the displayed formula for $DL$ implies that along any sequence approaching the ball, $DL/E$ has a convergent subsequence in $L^2$. For continuous $\psi$ we have $\psi\circ N_s\to\psi$ uniformly for $s\le a$. By density and the $L^2$ bound on composition, convergence holds in $L^2$ uniformly on compact subsets of $L^2$. Apply this to $DL/E$ to obtain \eqref{eq:small}.

Since $DL$ is homogeneous of degree zero, we have $DL(u-\tau v)=DL(N_\tau(u))$. Integrating along the segment and using Cauchy--Schwarz and \eqref{eq:small}, for $0\le s\le a$ we get
\[
 \int_{\Sph}|L(u-sv)-L(u)+s\ip{DL(u)}v|\dprob
 \le s\norm v_2\sup_{0\le\tau\le s}\norm{DL\circ N_\tau-DL}_2=o(E^2).
\]
For $0\le s\le 1$ set $I(s)=\int_{\Sph}(1+f)H(u-sv)\dprob$. The preceding estimate gives, for each fixed $0\le s<1$,
\begin{align*}
 I(s)&=\int_{\Sph}\left(\frac{1+f}{1+g}
 +\frac{s\ip{\nabla f}{\nabla g}}{d(1+g)^2}
 +\frac{s^2|\nabla f|^2}{2d^2(1+f)}\right)\dprob+o_s(E^2)\\
 &=1+\int_{\Sph}\left(g^2-fg+\frac{s}{d}\ip{\nabla f}{\nabla g}
 +\frac{s^2}{2d^2}|\nabla f|^2\right)\dprob+o_s(E^2).
\end{align*}
Here we used $|u-sv|=1+s^2|v|^2/2+O(|v|^4)$, $\int(f-g)\dprob=0$ and $\norm g_{H^1}\le E$.

\emph{Passing to the normal.} The body with radial function $1+g=A_K/\kappa_d$ is a dilate of the intersection body of $K$. It is convex by \cite{B}. Its gauge $H$ and therefore $I$ are convex. For $0<\eta<1/2$ we get
\[
 I(1)\ge 2I(1-\eta)-I(1-2\eta)
 =1+Q(f)-\frac{\eta^2}{d^2}\norm{\nabla f}_2^2+o_\eta(E^2).
\]
First let $K$ tend to the ball for fixed $\eta$, and then let $\eta\downarrow0$. This proves the assertion since $I(1)=J(K)/J(\B)$.
\end{proof}

\subsection*{Completion of the proof of Theorem~\ref{thm:near}}
By a linear map put $K$ in the position
\begin{equation}\label{eq:position}
 \int_K x\otimes x\,dx=\int_{\B}x\otimes x\,dx.
\end{equation}
If $K$ is close to $\B$ in Banach--Mazur distance, first take a linear image between $\B$ and $(1+\ve)\B$. If $M$ is the second moment matrix of this image, use $\alpha M^{-1/2}$ with the scalar $\alpha>0$ chosen to give \eqref{eq:position}. This map tends to the identity as $\ve\to0$. In these coordinates $\norm f_\infty$ is small.

We claim that for some $c_n>0$, in a sufficiently small neighborhood,
\begin{equation}\label{eq:quant}
 \frac{J(K)}{J(\B)}+\mathbf1_{\{n=3\}}\norm{f_6}_2^2
 \ge 1+c_n\norm f_{H^1}^2 .
\end{equation}
Indeed, by polar coordinates, \eqref{eq:position} says that
\[
 \int_{\Sph}\big((1+f)^{(n+2)/d}-1\big)u\otimes u\dprob(u)=0.
\]
The restrictions of quadratic forms to $\Sph$ span the harmonics of degrees zero and two. Expanding shows that $\norm{f_0}_2+\norm{f_2}_2=O_n(\norm f_2^2)$. On all other degrees the coefficients in $Q(f)+\mathbf1_{\{n=3\}}\norm{f_6}_2^2$ are bounded below by a positive multiple of $1+\lambda_k$, by \eqref{eq:spec}. In particular for $n=3$, $k=6$ the adjusted coefficient is $25/256$. Lemma~\ref{lem:uniform} proves \eqref{eq:quant} for smooth bodies.

Approximation by smooth origin-symmetric convex bodies, followed by the normalization \eqref{eq:position}, proves the general case. Indeed, the section functions converge uniformly, the surface area measures converge weakly, and the $H^1$ norm is lower semicontinuous under $L^2$ convergence. For $n\ge4$, equality with the ball thus forces $f=0$ in these coordinates. For $n=3$, every sufficiently close body with $J(K)<4$ satisfies $\norm{f_6}_2>\sqrt{c_3}\norm f_{H^1}$.

\section{The six planes of the decagonal sections}\label{geom}
We now turn to Theorem~\ref{thm}. We use the coordinates of Section~\ref{sec:poly}, so $P$ has edge length one. Put $S(x,y,z)=(z,x,y)$ and label the vertices of the original icosahedron by $\pm I_i$, where
\[
 I_{1+m}=S^m(0,1,\vp),\qquad I_{4+m}=S^m(0,-1,\vp),\qquad m=0,1,2 .
\]
Write $u_i=I_i/|I_i|$, $u_{-i}=-u_i$ and $h=\vp^2/|I_1|$. Unless otherwise specified, the indices of pentagons run over $\pm1,\ldots,\pm6$.
The twelve pentagons lie in the planes $\ip{u_j}x=h$. Their supporting half-spaces intersect in a dodecahedron $D$. Denote the twenty triangle normals by $t$, of length one. Their planes have distance $h_t=\vp^2/\sqrt3$ from the origin.

By Section~\ref{sec:poly}, the six central decagons have $6\cdot10=60$ sides, all edges of $P$. By edge transitivity every edge occurs once. Thus the six planes $u_i^\perp$ divide the rays from the origin into twelve pentagonal and twenty triangular regions, one per face. Similarly, the ten central hexagons have $10\cdot6=60$ sides. Each is a pentagon diagonal, since it has length $\vp$ and lies in a face. By symmetry every one of the $12\cdot5$ diagonals occurs once.

\subsection*{Three normals at an edge}
Suppose that $e$ separates pentagon $j$ from triangle $t$. Choose the sign of $i$ so that $e\subset u_i^\perp$ and $\ip{t}{u_i}>0$. In this plane write $y$ for a point of $e$, and $r$ for the outward unit normal to $e$ in the decagon. Directly from the coordinates,
\begin{equation}\label{geometry}
 \begin{gathered}
 u_j=s(r-bu_i),\qquad t=s_t(r+a u_i),\qquad
 R=\ip ry=\vp\cos(\pi/10),\\
 s=2/\sqrt5,\quad b=1/2,\quad
 a=1/(2\vp^2),\quad s_t=(1+a^2)^{-1/2},\quad L=a+b .
 \end{gathered}
\end{equation}
For example, take the edge with endpoints $(\vp,0,0)$ and $(\vp^2,\vp,-1)/2$. Then $i=1$, $u_j=(\vp,0,-1)/|I_1|$ and $t=(\vp,1/\vp,0)/\sqrt3$. Taking $r$ in the direction of the midpoint gives \eqref{geometry}. All other cases follow by symmetry.

In particular $h=sR$ and $h_t=s_t R$. For fixed signed $i$ the five such edges have midpoints $Rr_m$, $m=0,\ldots,4$. The $r_m$ are the five \emph{outward side normals} of pentagon $i$, viewed in the parallel central plane. To check the sign, observe that $\ip{u_j}{u_i}=-1/\sqrt5$. Thus $I_i$ and $-I_j$ are adjacent icosahedron vertices, where $I_{-i}=-I_i$. The radius from the center of pentagon $i$ to its vertex $(I_i-I_j)/2$ points in the direction of the projection of $-u_j$, namely $-r$. In a regular pentagon the side opposite this vertex has outward normal $r$.

\subsection*{Areas and weights}
In the rest of the paper let $F,F_t$ denote the areas of a pentagon and a triangle, and $A,B$ those of a decagon and a hexagon. We use
\begin{equation}\label{weights}
 \begin{gathered}
 F=\tfrac54\cot(\pi/5),\quad F_t=\sqrt3/4,\quad
 A=\tfrac52\cot(\pi/10),\quad B=\tfrac{3\sqrt3}2\vp^2,\\
 w=\frac{2F}{A^2}=\frac{sb}{A},\qquad
 \gamma=\frac{s_t a}{B},\qquad
 \frac{2F_t}{B^2|u_j\times t|}=\frac{\gamma}{s\vp}.
 \end{gathered}
\end{equation}
The last identity refers to a diagonal in pentagon $j$ contained in $t^\perp$, so $|\ip{u_j}t|=s_t a$. The factors two count opposite faces.

\section{Two estimates for the reciprocal section area}
Write $p_C(x)=\inf\{\lambda>0:x\in\lambda C\}$ for the gauge of $C$. Recall from Section~\ref{sec:harm} that $H_C(v)=|v|/A_C(v)$ for $v\ne0$ and $H_C$ is a norm. If $C\subset D$, then $H_C\ge H_D$. The functions $H_C$ converge locally uniformly under Hausdorff convergence to a body with interior.

\subsection*{The triangle normals}
For directions near $t$, the section of $D$ is a hexagon whose vertices move on the same six edges of $D$. At $t$ they are vertices of $P$ in the relative interiors of those edges. For $v\perp t$ one has
\begin{equation}\label{curvature}
 \frac1{H_D(t+v)}
 =B\left(1-\frac{7-3\sqrt5}{8}|v|^2+O(|v|^3)\right).
\end{equation}
Here are details of the computation. The left hand side is the area of the orthogonal projection of the section onto $t^\perp$. By the rotation of order three we need only one direction. Take $t_0=(1,1,1)$, $t=t_0/\sqrt3$, $v=\lambda(1,-1,0)/\sqrt3$. Put $e_0=(1,-1,0)$, $X=(-\vp^2,\vp,1)/2$, $W=(\vp,1,\vp^2)$ and use the cyclic shift $S$ as above. The vertices are $\pm Y_k$, $k=0,1,2$, where
\[
 Y_k=S^kX-\lambda\frac{\ip{e_0}{S^k X}}{\ip{t_0+\lambda e_0}{S^kW}}S^kW.
\]
Indeed the lines $S^kX+\R S^kW$ and their negatives carry the six edges. Taking indices modulo three gives the projected area
\[
 \sum_{k=0}^2 \ip{t}{Y_k\times Y_{k+1}}
 =B+\tfrac18(\sqrt{15}-3\sqrt3)\lambda^2+O(\lambda^3).
\]
In particular, $H_D$ has positive definite tangential Hessian at $t$. This persists uniformly for dodecahedra $D'$ obtained by slightly moving the twelve planes in opposite pairs, since the same intersection formulas depend smoothly on the planes. Convexity then gives, with $g_t'=\grad H_{D'}(t)$ and a fixed $c>0$,
\begin{equation}\label{coerc}
 H_{D'}(N)-g_t'\cdot N\ \ge\ c|\Pi_{t^\perp}N|^2
\end{equation}
for $N$ in any fixed compact annulus, where $\Pi$ denotes orthogonal projection. Indeed the tangent inequality is strict away from the positive ray through $t$, by strictness near the ray and convexity. At the unperturbed body $g_t=t/B$.

\subsection*{The pentagon normals}
There is a corner at $u_i$. For $v\perp u_i$ its one-sided derivative is
\begin{equation}\label{cusp}
 C_i(v)=\lim_{\lambda\downarrow0}
 \frac{H_P(u_i+\lambda v)-1/A}{\lambda}
 =\frac{L}{2A^2}\sum_{e\subset u_i^\perp}\int_e |v\cdot y|\ds_y.
\end{equation}
In fact the projected area is the sum of $\frac12\int_e R\,p_P(y-\lambda(v\cdot y)u_i)^{-2}\ds_y$. At an interior point of an edge oriented as in \eqref{geometry},
$R(p_P(y+z u_i)-1)=\max(-bz,az)$ for small $z$. Use the opposite sign on the other five edges. The linear terms cancel by the fivefold symmetry and the absolute value terms give \eqref{cusp}. The Lipschitz bound on the gauge justifies integration.

For $|v|=1$, replacing each edge by its midpoint in \eqref{cusp} gives
\[
 C_i(v)\ge\frac{LR}{A^2}\sum_{m=0}^4 |v\cdot r_m|
 \ge\frac{2LR}{A^2}\big(\sin(\pi/5)+\sin(2\pi/5)\big)
 = w\cos(\pi/10).
\]
The minimum of the sum occurs when one of the scalar products vanishes, by concavity between consecutive zeros. For an outward side normal $m$ of pentagon $i$ there is no sign change on any edge of the decagon. Thus $C_i(m)=2\vp LR/A^2=w$.

\subsection*{Interpolating between the normals}
The function below measures the cost of an intermediate normal at an edge. In the notation of \eqref{geometry} let
\begin{equation}\label{bfun}
 f(q)=H_P(r+qu_i),\qquad
 b_*(k)=f(k-b)-f(a)-\gamma(k-L),\qquad 0\le k\le L .
\end{equation}
It is independent of the edge. Since $H_P\ge H_D$ with equality at $t$, the tangent inequality for $H_D$ gives $b_*\ge0$. We will use
\begin{equation}\label{btangent}
 b_0:=b_*(0)=\frac1{sA}-\frac1{s_tB}+\gamma L,\qquad
 b_*(k)\ge b_0-d_* k,\qquad d_*=\gamma+w-sw .
\end{equation}
Indeed $r-bu_i=u_j/s$, and $u_i$ has component $-sb$ along $u_j$ and tangential component of length $s$ in the direction of the side normal of pentagon $j$. Hence $f'_+(-b)=-w+sw$ by \eqref{cusp}, which proves \eqref{btangent}. The two strict inequalities that we need are
\begin{equation}\label{num}
 d_*<\tfrac35 w,\qquad
 \frac{\gamma}{s}<M:=\frac{5b_0 R\Lambda}{3F},\qquad
 \Lambda=\vp-\frac{1}{4\vp}.
\end{equation}
For a direct check, $A=5R$, $F=A/(2\sqrt5)$, $R^2=(5+2\sqrt5)/4$ and $s_t=h_t/R$. Hence $w=1/(5\sqrt5 R)$, $\gamma=1/(9\vp^2R)$ and
\[
 \frac{\gamma}{w}=\frac{15\sqrt5-25}{18}<\frac12,\qquad
 \frac{b_0}{w}=\frac{65-25\sqrt5}{36},\qquad
 \frac{sM}{w}=\frac{4\Lambda}{3}\frac{b_0}{w}.
\]
Thus the two differences in \eqref{num}, after scaling, are
\[
 \frac35-\frac{d_*}{w}=\frac{89-39\sqrt5}{90}>0,\qquad
 \frac{sM-\gamma}{w}=\frac{125-55\sqrt5}{108}>0 .
\]

\section{An edge estimate and a pentagon identity}\label{sec:edge}
We give the two main inequalities before introducing the limiting procedure. Think of a plane perpendicular to an edge. A straight corner in this plane has two slopes with difference $L$. After a change of scale, rounding the corner gives a convex function $\ell(z)$ with slope $k(z)$ between $0$ and $L$. The variable $Z$ below describes how much the central section moves across the edge when the normal varies over a distant pentagon. Both $\ell$ and the distribution of $Z$ are unknown.

\begin{lemma}\label{edgelemma}
Suppose $\ell$ is nonnegative and convex on $\R$, $0\le k=\ell'\le L$ almost everywhere, and $\ell_-=\ell(-\infty)$. Let $Z$ be an integrable real random variable. For any random variable $0\le\omega\le1$ on the same probability space with $\E\omega=3/5$,
\begin{align}
 &w\E\ell(Z)-(w+\gamma)\ell(0)
   +\int_{-\infty}^0\big(f(k-b)-f(-b)+wk\big)\dz
   +\int_0^\infty b_*(k)\dz \nonumber\\
 &\hspace{35mm}\ge -\gamma\ell_-+\frac{5b_0}{3}\E(\omega Z).\label{edgeineq}
\end{align}
If $\omega$ stays a positive distance from both $0$ and $1$, equality implies that $Z$ is constant. If $Z=0$ almost surely, one can add $(w-d_*)(\ell(0)-\ell_-)$ to the right hand side.
\end{lemma}

\begin{proof}
Put $p(z)=\Prob(Z>z)$. By integrating $k$ between $0$ and $Z$, the left hand side equals
\[
 -\gamma\ell_-+\int_{\R}\left(b_*(k)+w p(z) k-b_0\one_{\{z<0\}}\right)\dz .
\]
The integrals are well defined since $\int_{-\infty}^0 k=\ell(0)-\ell_-$, $b_*$ is Lipschitz, and $\E|Z|<\infty$. By \eqref{btangent}, \eqref{num} and $b_*\ge0$,
\[
 b_*(k)+w p(z)k\ \ge\
 b_0\min\{1,5p(z)/3\}\ \ge\
 \tfrac53 b_0\E\big(\omega\one_{\{Z>z\}}\big).
\]
Integration gives \eqref{edgeineq}. The second inequality is strict whenever $0<p(z)<1$ and the weights are interior. For $Z=0$ use \eqref{btangent} on the negative half-line.
\end{proof}

Let $\Omega$ be a regular pentagon of side one. Label its vertices in cyclic order, with $q_m$ the unit vectors from the center to the vertices. Write $U_m$ for the triangle cut off at vertex $m$ by the diagonal joining the two neighboring vertices. Define
\begin{equation}\label{X}
 X=\frac1\vp\sum_{m=0}^4 q_m\one_{U_m}.
\end{equation}
As shown in Figure~\ref{fig}, $X$ is zero in the middle pentagon, equals $q_m/\vp$ in the part of just one triangle, and is the outward unit side normal where two triangles overlap. In particular, $|X|\le1$. Integrating the constant field $q_m/\vp$ on each $U_m$ gives
\begin{equation}\label{flux}
 \int_\Omega X\cdot\grad d\dx
 =\int_{\partial\Omega}d\ds-\frac1\vp\sum_{\text{diagonals }D_0}\int_{D_0}d\ds
 \qquad (d\in W^{1,1}(\Omega)).
\end{equation}
The boundary values are traces. Each side gets a contribution $\cos(\pi/5)/\vp=1/2$ twice, and each diagonal gets $-1/\vp$ once.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.16,line cap=round,line join=round]
\foreach \m in {0,1,2,3,4}{
  \coordinate (V\m) at ({54+72*\m}:1.65);
  \coordinate (C\m) at ({90+72*\m}:.630244);
}
\foreach \m in {0,1,2,3,4}{
  \pgfmathtruncatemacro{\n}{mod(\m+1,5)}
  \pgfmathtruncatemacro{\prev}{mod(\m+4,5)}
  \fill[teal!12] (V\m)--(C\prev)--(C\m)--cycle;
  \fill[orange!18] (V\m)--(V\n)--(C\m)--cycle;
}
\draw[black!75,thick] (V0)--(V1)--(V2)--(V3)--(V4)--cycle;
\draw[teal!70!black] (V0)--(V2)--(V4)--(V1)--(V3)--cycle;
\foreach \m in {0,1,2,3,4}{
 \draw[->,very thick,teal!70!black] ({54+72*\m}:.79)--({54+72*\m}:1.11);
 \draw[->,very thick,orange!58!black] ({90+72*\m}:.85)--({90+72*\m}:1.304);
}
\node at (0,0) {$0$};
\node[right] at (0,1.045) {\small$r_0$};
\node at (54:1.89) {\small$q_0$};
\node at (126:1.89) {\small$q_1$};
\begin{scope}[xshift=5.6cm]
 \draw[black!45,thin] (72:1.65) \foreach \a in {108,144,...,396}{--(\a:1.65)}--cycle;
 \foreach \m in {0,1,2,3,4}{
  \draw[black!67,line width=.85pt] ({72+72*\m}:1.65)--({108+72*\m}:1.65);
  \node at ({90+72*\m}:1.9) {\small$e_{\m}$};
 }
 \foreach \m in {2,3}{
  \draw[teal!75!black,line width=2.25pt] ({72+72*\m}:1.65)--({108+72*\m}:1.65);
 }
 \draw[teal!75!black,line width=2.25pt] (162:1.569243)--(180:1.65);
 \draw[teal!75!black,line width=2.25pt] (18:1.569243)--(0:1.65);
 \foreach \a in {18,162}{\fill[teal!75!black] (\a:1.569243) circle(1.32pt);}
 \draw[->,orange!58!black,very thick] (0,0)--(90:1.53);
 \node[right] at (0,.90) {\small$r_0$};
 \fill (0,0) circle(1pt);
\end{scope}
\end{tikzpicture}
\caption{The field $X$ on the pentagon and the choice of weights when $X=r_0$. The five side normals point to the midpoints of the five alternating edges $e_m$. The bold segments on the right carry weight one, the rest weight zero, before the final averaging. The two drawings have different scales.}
\label{fig}
\end{figure}

\begin{lemma}\label{weightslemma}
Give $\Omega$ uniform probability measure. For the outward unit normal $r_m$ of the side between vertices $m$ and $m+1$, let $e_m$ be the unit segment perpendicular to $r_m$ with midpoint $Rr_m$ in the parallel central plane. There are weights $\omega_m(x,y)$, $x\in\Omega$, $y\in e_m$, bounded away from $0$ and $1$, with $\E_x\omega_m(x,y)=3/5$ for each $m,y$, such that for every $d\in W^{1,1}(\Omega)$,
\begin{equation}\label{match}
 \frac{5b_0}3\sum_m\int_{e_m}\E_x\big[\omega_m(x,y)(-\grad d(x)\cdot y)\big]\ds_y
 =\frac{\gamma}{s}\int_\Omega X\cdot\grad d\dx .
\end{equation}
\end{lemma}

\begin{proof}
We identify the two parallel planes by translation. Index the vertices counterclockwise and let $r_m^\perp$ be the counterclockwise rotation of $r_m$ by $\pi/2$. Write
\[
 y_m(t)=Rr_m+t r_m^\perp,\qquad -1/2\le t\le1/2.
\]
We first construct weights $\theta_m(x,t)$ between zero and one, of sum three for each $x,t$, such that
\begin{equation}\label{moment}
 \sum_{m=0}^4\int_{-1/2}^{1/2}\theta_m(x,t)y_m(t)\,dt=-R\Lambda X(x)
 \quad\text{for almost all }x.
\end{equation}
The choices will be equivariant under the fivefold rotation, so for each fixed $t$ the five means $\E_x\theta_m(x,t)$ will be equal, hence all $3/5$.

The main case is $x\in U_j\cap U_{j+1}$, where $X=r_j$. Take both edges $e_{j\pm2}$ in full, omit $e_j$ and take the farther half of each of $e_{j\pm1}$, as measured from the supporting line of $e_j$. More precisely, with indices modulo five, put
\[
 \theta_{j\pm2}=1,\quad \theta_j=0,\qquad
 \theta_{j+1}=\one_{\{t>0\}},\quad \theta_{j-1}=\one_{\{t<0\}},
\]
taking the last two weights to be $1/2$ at $t=0$. See Figure~\ref{fig}. By reflection symmetry the sum in \eqref{moment} is parallel to $r_j$. Its component along $r_j$ is
\[
 -R\vp+R\cos(2\pi/5)-\tfrac14\sin(2\pi/5)
 =-R\left(\vp-\frac1{4\vp}\right)=-R\Lambda ,
\]
since $\sin(2\pi/5)=R/\vp$. The term involving the sine comes from the two half-edges. Retaining this term is important for the strict inequality in \eqref{num}.

In the middle pentagon use $\theta_m=3/5$, giving zero. Where $x$ belongs to $U_j$ alone, the average of the two choices on the adjacent overlaps gives the vector $-R\Lambda\cos(\pi/5)q_j$. Mix this average in proportion $1/(\vp\cos(\pi/5))$ with the constant weights to get $-R\Lambda q_j/\vp$. This proves \eqref{moment}. The boundaries between regions are immaterial.

Finally put $\xi=\gamma/(sM)\in(0,1)$ and
\[
 \omega_m(x,y_m(t))=(1-\xi)\tfrac35+\xi\theta_m(x,t).
\]
These weights have the required means and are bounded away from both endpoints. By \eqref{moment} the left hand side of \eqref{match} equals
$\xi(5b_0R\Lambda/(3F))\int_\Omega X\cdot\grad d\dx$, as required.
\end{proof}

\section{Choosing coordinates for the perturbed body}\label{sec:coordinates}
Suppose the lower bound of Theorem~\ref{thm} fails. By linear invariance take a sequence of origin-symmetric bodies $K\to P$ in the Hausdorff metric such that
\begin{equation}\label{contradiction}
 \Delta=d_{BM}(K,P)-1>0,\qquad
 \limsup\frac{J(K)-J(P)}{\Delta^2}\le0 .
\end{equation}
We suppress the sequence index. Write $p=p_K$. In each direction $u_j$ take a supporting plane at the point of $\p K$ on the ray, and use opposite planes in opposite directions. Write them as
$\ip{v_j}{x}=h$. Necessarily $v_j\to u_j$, since the original ray meets a face interior. A linear map tending to the identity makes $v_j=u_j$ for $j=1,2,3$. After this change the contact points still tend to the original face centers.

Let $D'=\{x:v_j\cdot x\le h\ \text{for all signed }j\}$, so $K\subset D'$. Set
\[
 \eta_j=v_j/|v_j|,\qquad h_j=h/|v_j|,\qquad
 \delta=\max_j|v_j-u_j|.
\]
Use the same division of rays as before, now by $\eta_i^\perp$. Any three of the six original axes are linearly independent, so the incidences persist. Represent a pentagonal region by the pentagon $\Omega_j'$ in the plane $\eta_j\cdot x=h_j$, and a triangular one by the triangle $T'$ in the fixed plane $t\cdot x=h_t$. Use $\Omega_j,T$ for their unperturbed versions. Along a common boundary these two representatives of the rays may have different lengths. We always represent the edge $e'$ in the pentagon plane. On $\Omega_j'$ let
\[
 D_j(x)=h_j(p(x)-1)\ge0 .
\]
This is a convex function vanishing at the contact point. We need to keep track of the motion of the supporting planes, the variation of the gauge on the triangles and the amount by which the body recedes from a pentagon plane along its sides. Accordingly, we put
\begin{equation}\label{eps}
 \ve=\delta^2+\U+\sum_j\int_{\p\Omega_j'}D_j\ds,\qquad
 \U=\sum_T\int_{T'}|\grad_{T'} p|^2\dx.
\end{equation}
Here gradients on planes are tangential. The gauges converge locally uniformly, have uniformly bounded Lipschitz constants, and their gradients converge at interior points of the old faces wherever defined. These facts follow from the supporting plane inequality for convex functions. Hence $\ve\to0$. Equality $\ve=0$ would force the original body, by convexity on the pentagons and constancy on the triangles.

\begin{lemma}\label{rigid}
In these coordinates $\Delta=O(\sqrt\ve)$ and $\delta^2=o(\ve)$.
\end{lemma}

\begin{proof}
Start with an arbitrary subsequence and pass to a further one on which the vectors $(v_j-u_j)/\sqrt\ve$ converge. Pull each $T'$ back to $T$ by its affine vertex correspondence and consider $(p-1)/\sqrt\ve$ there. Its gradient is bounded in $L^2$. On the edge in $\eta_i^\perp$ adjacent to pentagon $j$, its trace differs from
\[
 \frac{v_j\cdot x/h-1}{\sqrt\ve},\qquad x\in T',
\]
by $O(\sqrt\ve)$ in $L^1$. Indeed, on the same ray in $\Omega_j'$ the difference before division by $\sqrt\ve$ is $D_j/h_j$, and the radial change between edge segments has bounded Jacobian and scaling factor. The displayed affine functions converge on each closed edge after pullback, since the vertices move smoothly and the unperturbed numerator vanishes there. Poincar\'e's inequality with a boundary mean now bounds the functions in $H^1(T)$.

We first check the assertion about $\Delta$. On each side of a pentagon the nonnegative, uniformly Lipschitz function $D_j$ has integral $O(\ve)$, so its maximum there is $O(\sqrt\ve)$. By convexity this holds throughout the pentagon. The radial change of representatives just used gives $|p-1|=O(\sqrt\ve)$ on $\p T'$, and the upper bound on $p-1$ holds throughout $T'$ by convexity. To bound it from below, note that $\|p-1\|_{L^2(T')}=O(\sqrt\ve)$ by the preceding paragraph. If $p-1$ has minimum $-m$ at $x_*$, then on $(x_*+T')/2$ it is at most $-m/2+O(\sqrt\ve)$. Hence $m=O(\sqrt\ve)$ whenever positive. The reference polygons are within $O(\delta)$ of their original faces, so $p_P=1+O(\delta)$ on them. They represent all rays, hence $p/p_P=1+O(\sqrt\ve)$, proving the desired bound on $\Delta$.

For the second assertion, take a further subsequence converging weakly in $H^1(T)$. By continuity of the trace operator and the $L^1$ convergence on the sides, the weak limit has the three affine traces obtained above. They must agree at the corners. Otherwise the integral of the squared gradient in circular sectors about a corner is bounded below by a positive multiple of $\int_0^\rho dr/r$, by Cauchy--Schwarz on the arcs. Thus, at a vertex on $\eta_i^\perp\cap\eta_l^\perp$ between pentagons $j,k$ with the appropriate signs,
\begin{equation}\label{det}
 \det(v_i,v_l,v_j-v_k)=o(\sqrt\ve).
\end{equation}
Indeed the vertex of $T'$ is a nonzero bounded multiple of $v_i\times v_l$, with the multiple bounded away from zero.

For clarity we give the small rank calculation which finishes the proof. Put $V_i=|I_1|v_i$ and $[i,l,W]=\det(V_i,V_l,W)$. Among the expressions in \eqref{det}, up to constant factors and signs, are
\begin{equation}\label{rows}
 [1,4,V_2-V_5],\qquad [4,5,V_1-V_3],\qquad [1,2,V_3+V_4],
\end{equation}
and their cyclic shifts under $(123)(456)$. The corresponding vertex directions are $(1,0,0)$, $(1,\vp^2,\vp)$ and $(1,\vp^2,-\vp)$. Write
\[
 \lim (V_{4+m}-I_{4+m})/\sqrt\ve=S^m(x_m,y_m,z_m),
 \qquad m=0,1,2,
\]
with $S$ the cyclic coordinate shift. Divide \eqref{det} by $\sqrt\ve$ and use that $V_1,V_2,V_3$ are fixed. The first and third equations in \eqref{rows} give $x_0=-\vp z_1$ and $x_0+\vp^2 y_0-\vp z_0=0$. Thus, with indices modulo three,
\[
 x_m=-\vp z_{m+1},\qquad y_m=(z_m+z_{m+1})/\vp .
\]
The second equation becomes
$(1/\vp,\vp,1)\cdot\big((z_1,x_1,y_1)-(x_0,y_0,z_0)\big)=0$,
or $z_0+z_2=z_1/\vp$. The cyclic shifts first give $\sum z_m=0$ and then $z_m=0$ for all $m$. All the limiting vectors are therefore zero. Since the initial subsequence was arbitrary, $\delta^2=o(\ve)$.
\end{proof}

\section{Limits along the edges}\label{sec:profile}
On passing to a subsequence, on the interiors of the pentagons we have
\[
 D_j/\ve\longrightarrow d_j\quad\text{locally uniformly},\qquad
 \grad D_j/\ve\longrightarrow\grad d_j\quad\text{almost everywhere}.
\]
We identify the nearby planes by rigid motions tending to the identity. The $d_j$ are nonnegative convex functions, zero at the centers, in $W^{1,1}(\Omega_j)$. Here are useful details concerning the boundaries. A bound on the integral of a nonnegative convex function on the boundary of these polygons bounds it on compact interior sets. Indeed, average the chord inequality at an interior point over the directions of the chords through it. The angular measure of an element of the boundary is at most its length divided by the distance of the point to the boundary. Integrating the variation on parallel chords in two directions also bounds the $L^1$ norm of the gradient by a constant times the boundary integral. The integrals of the functions over a boundary strip tend uniformly to zero with its width, by interpolation from the center to the boundary. This proves the asserted compactness, including $L^1$ convergence of the functions. The limiting edge traces are the interior radial limits almost everywhere.

\subsection*{Coordinates along a decagon}
For $e'$ in $\eta_i^\perp$ between $\Omega_j'$ and $T'$ take the sign as in \eqref{geometry}, and write
\[
 s'=|\eta_j\times\eta_i|,\quad b'=-\eta_j\cdot\eta_i/s',\quad
 r'=\Pi_{\eta_i^\perp}\eta_j/s',\quad R'=h_j/s'.
\]
Write $y'$ for a point of $e'$ corresponding affinely to $y\in e$. In this paragraph and below these primed edge quantities depend on $e$. Define for $z\in\R$
\begin{equation}\label{profile}
 \ell_e'(y,z)=\frac{R'}{\ve}\left(p(y'+\ve z\eta_i)
       -\frac{\eta_j\cdot(y'+\ve z\eta_i)}{h_j}\right).
\end{equation}
The prime here denotes the varying body. This function is nonnegative, convex in $(y,z)$ and uniformly Lipschitz in $z$. At $z=0$ it equals $D_j(y')/(s'\ve)$. By \eqref{eps} its integral there is bounded, so convexity bounds its values on compact subsegments of $e^\circ$. The Lipschitz bound in $z$ then gives local boundedness on $e^\circ\times\R$, hence local equicontinuity by convexity.

Thus, after extraction, $\ell_e'\to\ell_e$ locally uniformly on $e^\circ\times\R$ and the measures $\ell_e'(y,0)\ds_y$ converge weakly on the closed edge to
\[
 \ell_e(y,0)\ds_y+\mu_e,\qquad
 m_e:=\mu_e(e)\ge0 ,
\]
where $\mu_e$ is supported on the two endpoints. For instance, a cut of depth $\sqrt\ve$ can give values of order $1/\sqrt\ve$ on a segment of length of order $\sqrt\ve$. This is why we keep the endpoint masses. They are unchanged if $0$ is replaced by a uniformly convergent sequence of continuous functions of $y$, since the differences of the densities are uniformly bounded by the Lipschitz estimate in $z$. We write $k_e=\p_z\ell_e$ and $\ell_{e,-}=\lim_{z\to-\infty}\ell_e(y,z)$.

For almost all $(y,z)$ in these coordinates we have
\begin{equation}\label{nstrip}
 R'\grad p(y'+\ve z\eta_i)\ \longrightarrow\ r+(k_e(y,z)-b)u_i,\qquad 0\le k_e\le L .
\end{equation}
In fact every cluster point of the left side belongs to the segment between $u_j/s$ and $t/s_t$, by the subgradient inequality at the original edge. Its $u_i$ component is determined by differentiation in $z$ in \eqref{profile}, since derivatives of convergent convex functions converge at differentiability points of the limit. All surface formulas here and below hold almost everywhere, as the coordinates parametrize rays transversally.

We shall also use
\begin{equation}\label{traces}
 \ell_{e,-}(y)\ \ge\ \frac{\tr d_j(y)}s,
 \qquad
 \int_e\int_0^\infty (L-k_e(y,z))^2\dz\ds_y<\infty .
\end{equation}
For the first, fix $z$ and extend $D_j$ by the same formula to its entire plane. Radially projecting $y'+\ve z\eta_i$ onto this plane gives $x'$ with
\[
 \ell_e'(y,z)=\frac{1-b'\ve z/R'}{s'\ve}D_j(x').
\]
Apply convexity between $x'$ and the face center, let the sequence tend to the limit at an interior interpolation point, then approach the edge. This gives the trace bound first for rational $z$ and hence for all $z$.

For the second assertion work first with $y$ in a compact subsegment of the open edge and $0<z<N$. These rays belong to the triangle. On projection to its fixed plane the Jacobian is comparable to $\ve$ in $(s_y,z)$ coordinates, with limiting ratio $1/s_t$ to $\ve$. Indeed the edge direction and $\eta_i$ are orthonormal, and the radial projection from the plane $r'\cdot x=R'$ to $t\cdot x=h_t$ has Jacobian $(R'/h_t)(h_t/(t\cdot x))^3=1/s_t+o(1)$ here. The gradient of the gauge is constant along rays. By \eqref{nstrip} its projection onto $t^\perp$ has limiting length $s_t(L-k_e)/R$. Use $\U\le\ve$ and Fatou's lemma, then exhaust the strip. In particular
\begin{equation}\label{recession}
 \lim_{z\to+\infty}\ell_e(y,z)/z=L\quad\text{for almost every }y,
\end{equation}
by monotonicity of $k_e$.

\section{Accounting for the change in area}\label{sec:areas}
We recall two formulas. In a plane with unit normal $n$ at positive distance $h_0$ from the origin, the parametrization $x\mapsto x/p(x)$ of $\p K$ has vector area element
\begin{equation}\label{area}
 N\dx=\frac{h_0\grad p(x)}{p(x)^3}\dx .
\end{equation}
Indeed this follows by taking the cross product of the two derivatives and using $\grad p(x)\cdot x=p(x)$. Thus the contribution to $J$ is $\int H_K(N)\dx$. The integral of $N$ is also one half the boundary integral of $p(x)^{-2}x\times dx$, with positive orientation. This follows from the vector area formula, or by integration by parts in the plane.

\subsection*{A family of large perturbations}
The preceding formulas already settle one case without any smallness assumption. If $P\subset K\subset D$, then
\[
 J(K)\ge J(P),\quad\text{with equality only for }K=P.
\]
Indeed, the pentagon patches are unchanged, and $P,D$ have identical sections perpendicular to each $u_i$, since each side of the decagon lies on a supporting plane of $D$. On a triangle patch, use $H_K(N)\ge H_D(N)\ge(t/B)\cdot N$. The boundary of this patch is unchanged, so its vector area is $F_t t$. By \eqref{coerc}, equality forces a constant gauge on each triangle, necessarily one. This allows any convex enlargement of the triangular faces within the dodecahedron.

\subsection*{A linear term on each patch}
In each $\eta_i^\perp$ let
\[
 A_i^0=\frac12\sum_{e'\subset\eta_i^\perp} R'|e'|,\qquad
 G_i=\eta_i/A_i^0,\qquad G_t=g_t'=\grad H_{D'}(t).
\]
The superscript zero refers to the reference edges $e'$ in the pentagon planes. Along these edges $p$ need not be one. Put
\[
 \calP=\sum_j\int_{\Omega_j'}\big(H_K(N)-G_j\cdot N\big)\dx,\qquad
 \calT=\sum_T\int_{T'}\big(H_K(N)-G_t\cdot N\big)\dx .
\]
We claim that
\begin{equation}\label{account}
 \frac{J(K)-J(P)}{\ve}
 =\frac{\calP+\calT}{\ve}-(w+\gamma)
 \sum_e\left(\int_e\ell_e(y,0)\ds_y+m_e\right)+o(1).
\end{equation}
Indeed, the sum of the linear terms along the edge between $j$ and $t$ is
\[
 \tfrac12\, (G_t-G_j)\cdot\eta_i\,R'\int_{e'}p(y')^{-2}\ds_{y'}.
\]
Here we use the same representative $y'$ on both sides, since the boundary integrand is unchanged by radial reparametrization. The signs follow from $\eta_i\cdot t>0$ and $\eta_i\cdot\eta_j<0$.

Replacing $p(y')^{-2}$ by one in the sum over edges gives a smooth function of the six vectors $v_i$ near the unperturbed configuration. Smoothness follows from the fixed incidences and the smooth dependence used in \eqref{curvature}. Its value there is $J(P)$ and its derivative vanishes. To see this, consider the six vectors as independent variables before imposing $v_j=u_j$ for $j=1,2,3$. A rotation of order five fixing $u_i$ forces the corresponding derivative vector to be parallel to $u_i$, and the scalar factors are all equal by symmetry. Common scaling of the $v_i$ leaves the sum unchanged, since the product $R'|e'|$ and the vectors $G$ scale by reciprocal factors. Thus all six derivative vectors vanish. The error is therefore $O(\delta^2)=o(\ve)$ by Lemma~\ref{rigid}. Finally $(G_t-G_j)\cdot\eta_i\to\gamma+w$, and $R'(p(y')-1)=\ve\ell_e'(y,0)$. The expansion of $p^{-2}$ has integrated remainder $o(\ve)$ by uniform convergence on the edges. This proves \eqref{account}.

\subsection*{The triangular patches}
There are two nonnegative terms,
\[
 H_K(N)-G_t\cdot N
 =\big(H_K(N)-H_{D'}(N)\big)+\big(H_{D'}(N)-G_t\cdot N\big).
\]
By \eqref{area} and \eqref{coerc} the integral of the second term controls $\U$, so
\begin{equation}\label{Tstrong}
 \calT\ge c_1\U,\qquad c_1>0.
\end{equation}
We also have the more precise lower estimate
\begin{align}
 \liminf\frac{\calT}{\ve}
 \ \ge\ &\frac{\gamma}{s\vp}
 \sum_j\sum_{D_0\subset\Omega_j}\int_{D_0}d_j\ds
 +\sum_e\int_e\int_0^\infty b_*(k_e)\dz\ds_y .\label{T}
\end{align}
Here and below $D_0$ runs over the five diagonals.

We give the details, as different parts of the triangular patch enter the two estimates on the right. First let $n'\to t$ be any unit normals. The section of $D'$ perpendicular to $n'$ has six sides. A compact subsegment of the relative interior of each limiting diagonal is approached by segments in the corresponding $\Omega_j'$. On such a segment the area lost in passing from $D'$ to $K$ is computed by radial integration in the section plane. The distance of its line from the origin is $h_j/|\eta_j\times n'|$, and the integrand for the loss is
\[
 \frac{h_j}{2|\eta_j\times n'|}(1-p(x)^{-2})
 =\ve\frac{d_j(x_0)+o(1)}{|u_j\times t|},
\]
where $x$ tends to the corresponding point $x_0$ of the diagonal. The loss elsewhere is nonnegative. Exhaust the open diagonals and divide by the product of the two section areas, which tends to $B^2$. At almost every interior point of $T$ we have $N\to t$. Fatou's lemma for the first term, with the two opposite triangles counted, now gives the first sum in \eqref{T} by \eqref{weights}.

To get the edge contribution in \eqref{T}, keep both terms on the strips of rays through $y'+\ve z\eta_i$ for $0<z<N_0$, with $y$ in a compact subsegment of $e^\circ$. These strips are disjoint for sufficiently small $\ve$ with the truncations fixed. The affine plane parametrized by $y'+\ve z\eta_i$ has unit normal $r'$ and distance $R'$ from the origin. In this chart the vector area divided by $\ve\ds_y\dz$ is
\[
 \frac{|e'|}{|e|}\,\frac{R'\grad p(y'+\ve z\eta_i)}{p(y'+\ve z\eta_i)^3}
 \ \longrightarrow\ r+(k_e-b)u_i
\]
by \eqref{area} and \eqref{nstrip}. Since $H_K\to H_P$ and $G_t\to t/B$, the limiting excess is exactly $b_*(k_e)$ of \eqref{bfun}. There is no double counting. For any fixed compact subsets of the triangle interiors used in the diagonal bound, the strips eventually miss all these subsets. First take the lower limit with both truncations fixed, then exhaust the interiors and the strips separately.

\section{The pentagonal patches}\label{pent}
We first examine $H_K$ at angular distance of order $\ve$ from the pentagon normals. For an edge of the decagon in $u_i^\perp$ let $\sigma_e=1$ if it is oriented by $i$ in \eqref{geometry}, and $\sigma_e=-1$ if it is oriented by $-i$. For $W'\perp\eta_i$ tending to $W\perp u_i$ we have
\begin{equation}\label{angular}
 \frac{H_K(\eta_i+\ve W')-1/A_i^0}{\ve}\ \longrightarrow\
 \Phi_i(W):=\frac1{A^2}\sum_{e\subset u_i^\perp}
 \left(m_e+\int_e\ell_e(y,-\sigma_e W\cdot y)\ds_y\right).
\end{equation}
Indeed, projecting the tilted section onto $\eta_i^\perp$ and integrating over the ten sectors gives the exact formula
\[
 \frac1{H_K(\eta_i+\ve W')}
  =\frac12\sum_{e'\subset\eta_i^\perp}
    \int_{e'} R'\,p(y'-\ve(W'\cdot y')\eta_i)^{-2}\ds_{y'} .
\]
The sectors fit because consecutive endpoints lie on the same rays. With $z=-\sigma_e W'\cdot y'$ the gauge is $1+\ve(\ell_e'(y,z)-b'z)/R'$. Its convergence to one is uniform, and the $L^1$ norms of the coefficients of $\ve$ are bounded. Thus the integrated Taylor remainder is $o(\ve)$. The terms linear in $z$ cancel in the limit by the fivefold symmetry. The remaining terms give \eqref{angular}, including the masses at the endpoints. Convergence is locally uniform in $W$.

\subsection*{A uniform lower bound}
We need to control points arbitrarily close to a vertex, where the small-angle expansion alone gives no estimate. For unit $V\perp u_i$,
\[
 \lim_{m\to\infty}\Phi_i(mV)/m=C_i(V).
\]
Indeed, use \eqref{recession} on the positive half-line and boundedness of $\ell_e(y,z)$ by $\ell_e(y,0)$ on the negative half-line. The resulting integrals of positive parts give \eqref{cusp} by symmetry. The convergence is uniform in $V$ by the Lipschitz bounds. Since $C_i(V)\ge w\cos(\pi/10)>5w/6$, fix $m$ so large that all secant slopes $(\Phi_i(mV)-\Phi_i(0))/m$ exceed $5w/6$. By \eqref{angular} the same holds for the secants of $H_K$ from $\eta_i$ to $\eta_i+m\ve V'$ for all unit $V'\perp\eta_i$ and all sufficiently small $\ve$. Convexity continues this bound to larger distances. For smaller distances use the uniform Lipschitz bound and $H_K(\eta_i)=1/A_i^0+O(\ve)$. By homogeneity, for $N\cdot\eta_i>0$,
\[
 H_K(N)-G_i\cdot N\ \ge\
 \tfrac56 w\,|\Pi_{\eta_i^\perp}N|-C\ve |N|.
\]
On $\Omega_i'$ the scalar product is positive for the area vector \eqref{area} once $K$ is close to $P$. Indeed every incident facet normal of $P$ makes an acute angle with $u_i$, even at a vertex, and one can pass to cluster points of the gauge gradients. Since $\Pi_{\eta_i^\perp}N=\grad D_i/p^3$ and $p\to1$ uniformly there, we obtain, with $\beta=4w/5$,
\begin{equation}\label{pentuniform}
 H_K(N)-G_i\cdot N\ \ge\ \beta\,|\grad D_i|-C'\ve .
\end{equation}

\subsection*{Interior, edge and remaining contributions}
Let $Z_e(x,y)=-\grad d_i(x)\cdot y$ for the edge oriented by $i$, with $x$ uniform in $\Omega_i$. Define
\[
 B_e=m_e+\int_e\left(\ell_{e,-}-\frac{\tr d_j}s\right)\ds_y\ge0,\qquad
 \zeta=\beta s\cos(\pi/5)=\frac{4\vp}{5\sqrt5}\,w>\frac w2>\gamma .
\]
With $\ell_{e,-}$ and $m_e$ as in Section~\ref{sec:profile}, we claim
\begin{align}
 \liminf\frac{\calP}{\ve}\ \ge\
 &\ w\sum_e\left(m_e+\int_e\E\ell_e(y,Z_e)\ds_y\right)
   +\zeta\sum_e B_e \nonumber\\
 &+\sum_e\int_e\int_{-\infty}^0
       \big(f(k_e-b)-f(-b)+wk_e\big)\dz\ds_y .\label{pentbound}
\end{align}

On compact subsets of the pentagon interiors, \eqref{area} gives
$\Pi_{\eta_i^\perp}N=\grad D_i/p^3$, $N\cdot\eta_i\to1$. Hence the excess divided by $\ve$ tends to $\Phi_i(\grad d_i(x))$. Indeed, factor out $N\cdot\eta_i$ and apply \eqref{angular} with $W'=\Pi_{\eta_i^\perp}N/(\ve N\cdot\eta_i)$. Integration gives the first sum in \eqref{pentbound}. Each edge occurs for two opposite pentagons with the same distribution of the argument, since $K=-K$. Their combined factor is $2F/A^2=w$.

On the strips $-N_0<z<0$ along compact subsegments of $e^\circ$, the same chart as in the proof of \eqref{T} gives the last integrand in \eqref{pentbound}. Here the linear term is $u_j/A$ applied to $r+(k_e-b)u_i$, which gives $f(-b)-wk_e$.

It remains to justify retaining the term $\zeta\sum B_e$. This is useful when the perturbation concentrates at the ends of the edges or at distances much larger than $\ve$ from an edge. On $\Omega_j'$ use the linear field
\[
 Y_j'(x)=\beta(x-h_j\eta_j)/\rho_j',\qquad
 \rho_j'=\max_{\Omega_j'}|x-h_j\eta_j|.
\]
Subtract $Y_j'\cdot\grad D_j$ from the excess before dividing by $\ve$. The result after division is bounded below uniformly by \eqref{pentuniform}. Thus the interior and strip limits give a lower bound for the modified integral, by exhaustion and Fatou's lemma. More explicitly, first keep compact interior sets and finitely truncated strips disjoint, use the uniform lower bound on their complement, then exhaust the interiors and the strips. The limiting strip integrand after subtraction is nonnegative by the same bound, since a strip has area of order $\ve$.

Write $Y_j$ for the limiting field and $\lambda_0=\beta\cos(\pi/5)$ for its normal component on the sides. On an edge $D_j(y')/\ve=s'\ell_e'(y,0)$. By integration by parts on the full polygon, the weak convergence of these boundary measures and the $L^1$ convergence inside,
\[
 \lim\int_{\Omega_j'}Y_j'\cdot\frac{\grad D_j}{\ve}\dx
 =s\lambda_0\sum_{e\subset\p\Omega_j}
 \left(m_e+\int_e\ell_e(y,0)\ds_y\right)-\int_{\Omega_j}d_j\operatorname{div}Y_j\dx.
\]

The subtracted interior integral is $\int_{\Omega_j}Y_j\cdot\grad d_j\dx$. In the strip the subtraction per $\ds_y\dz$ tends to $s\lambda_0 k_e$. Indeed, project the limiting area vector $r+(k_e-b)u_i=u_j/s+k_e u_i$ onto $u_j^\perp$. This gives $s k_e$ times the outward side normal. Consequently after adding back the full integral, the remainder per edge is
\[
 \zeta\left(m_e+\int_e\ell_e(y,0)\ds_y
 -\frac1s\int_e\tr d_j\ds_y-\int_e\int_{-\infty}^0 k_e\dz\ds_y\right)=\zeta B_e.
\]
This proves \eqref{pentbound}.

\section{Completion of the proof of Theorem~\ref{thm}}\label{sec:end}
By \eqref{contradiction} and Lemma~\ref{rigid}, $\limsup (J(K)-J(P))/\ve\le0$. Apply \eqref{account}, \eqref{T} and \eqref{pentbound}. At almost every point of each edge use Lemma~\ref{edgelemma} with $\ell(z)=\ell_e(y,z)$ and $Z=Z_e(x,y)$. For the five edges oriented by each fixed $i$, use Lemma~\ref{weightslemma} on $\Omega_i$. For each fixed $y\in e_m$ the random variable $\omega_m(x,y)$ has mean $3/5$ in $x$, as required in Lemma~\ref{edgelemma}. The endpoint terms in \eqref{account} and the first sum in \eqref{pentbound} leave $-\gamma m_e$. We obtain
\begin{align*}
 0\ \ge\ \liminf\frac{J(K)-J(P)}{\ve}
 &\ge \sum_e\left(\zeta B_e-\gamma m_e-\gamma\int_e\ell_{e,-}\ds_y\right)\\
 &\quad+\frac{\gamma}{s\vp}\sum_j\sum_{D_0\subset\Omega_j}\int_{D_0}d_j\ds
       +\frac{\gamma}{s}\sum_j\int_{\Omega_j}X\cdot\grad d_j\dx\\
 &= (\zeta-\gamma)\sum_e B_e\ \ge\ 0,
\end{align*}
where the last equality is the pentagon identity \eqref{flux}. The two ways of grouping the sixty edges are important here. In \eqref{match} we group them by the plane containing them. In \eqref{flux} we group them by the pentagon to which they belong.

Thus all $B_e=0$ and equality holds in Lemma~\ref{edgelemma} almost everywhere. As the weights are interior, $\grad d_i(x)\cdot y$ is constant in $x$ almost everywhere for almost every $y$ of each corresponding edge. Two linearly independent $y$ suffice to conclude that $d_i$ is affine. Since it is nonnegative and vanishes at an interior point, $d_i=0$. This holds for every $i$. Hence $m_e=0$, $\ell_{e,-}=0$ almost everywhere, and $Z_e=0$. The last assertion of Lemma~\ref{edgelemma} now forces $\ell_e(y,0)=0$ almost everywhere.

It follows that $\sum_j\int_{\p\Omega_j'}D_j\ds=o(\ve)$. By Lemma~\ref{rigid} and \eqref{eps}, $\U/\ve\to1$. But \eqref{pentbound} gives $\liminf\calP/\ve\ge0$ and \eqref{Tstrong} gives $\liminf\calT/\ve\ge c_1>0$. This contradicts \eqref{account} and proves the lower bound.

\subsection*{Sharpness of the exponent}
Cut off two opposite vertices in the direction of the first coordinate,
\[
 K_\tau=P\cap\{x:|x_1|\le\vp-\tau\},\qquad \tau>0 .
\]
The two changes take place in balls of radius $O(\tau)$, since the coordinate functional has a unique maximizer and minimizer on the finite vertex set. The areas of the deleted and added boundary patches are $O(\tau^2)$ and every central section loses at most $O(\tau^2)$ in area, uniformly in the direction. Hence $J(K_\tau)=J(P)+O(\tau^2)$.

Certainly $d_{BM}(K_\tau,P)-1=O(\tau)$. If this difference were $o(\tau)$ along a sequence, there would be linear maps $L_\tau$ with $d_H(L_\tau P,K_\tau)=o(\tau)$, where $d_H$ denotes Hausdorff distance. Passing to a subsequence and composing on the right with a symmetry of $P$, we may suppose $L_\tau\to\mathrm{Id}$. Indeed the maps and their inverses are bounded and any limiting map preserves $P$.

For each uncut vertex $v$, choose three independent directions in the interior of its normal cone. In each direction $u$ the support values of $L_\tau P$ and $K_\tau$ are respectively $u\cdot L_\tau v$ and $u\cdot v$ for small $\tau$. Thus $L_\tau v=v+o(\tau)$. The uncut vertices span $\R^3$, so $L_\tau=\mathrm{Id}+o(\tau)$, impossible in the cutting direction. This proves that $d_{BM}(K_\tau,P)-1$ has order $\tau$ and completes the proof.\hfill$\square$

\section{Simultaneous vertex cuts up to contact}\label{cuts}
Here is one family for which we can go beyond a small neighborhood. It also gives an independent way of checking the scale in Theorem~\ref{thm}. At each vertex $v$ cut perpendicularly to $v$ to depth $\tau_v=\tau_{-v}\ge0$. In other words put
\[
 K=P\cap\bigcap_v\{x:\ip{x}{v/\vp}\le\vp-\tau_v\}.
\]
Write $q=1/(2\vp)$ and suppose $\tau_v+\tau_{v'}\le q$ whenever $v,v'$ are adjacent. This allows the cuts to meet along any number of edges.

\begin{theorem}\label{cutprop}
For the above truncations, summing over all thirty vertices,
\[
 J(K)-J(P)\ \ge\
 \left(\frac4{25}+\frac{8\sqrt5}{5}-\frac{56}{15}\right)\sum_v\tau_v^2.
\]
The coefficient is $4(30\sqrt5-67)/75=.004375\ldots>0$.
\end{theorem}

\begin{proof}
A cut at $(\vp,0,0)$ of depth $\tau\le q$ removes the fraction $\tau/q$ of each incident edge. Other vertices have first coordinate at most $\vp-q$. The caps have disjoint interiors. Indeed the vertices of each cap are the original vertex and the four points on the incident edges, all in the retained half-spaces for the other cuts.

Near this vertex the boundary is given by
\[
 x_1=\vp-\max\{\vp^{-2}|x_2|,\vp^{-1}|x_3|\}.
\]
Consequently the added rectangle has area $4\vp^3\tau^2$. The area lost by each incident face is $a_t\tau^2$ for a triangle and $a_p\tau^2$ for a pentagon, where
\[
 a_t=\vp^3\sqrt{1+\vp^{-4}},\qquad a_p=\vp^3\sqrt{1+\vp^{-2}} .
\]
In fact the projections of the four deleted pieces partition the rectangle into four triangles of equal area. The section of $P$ perpendicular to the first coordinate axis has area $\vp^4$. Its vertices in the $(x_2,x_3)$ plane are $(\pm\vp,0)$, $(0,\pm\vp)$ and $(\pm\vp^2/2,\pm\vp/2)$. Thus with the \emph{original} section areas in all denominators, the net change per vertex is
\[
 \left(\frac{4\vp^3}{\vp^4}-\frac{2a_t}{B}-\frac{2a_p}{A}\right)\tau^2
 =\left(\frac{8\sqrt5}{5}-\frac{56}{15}\right)\tau^2.
\]
We next estimate how much is gained from the decrease of the section areas. It suffices to do this for the pentagon normals alone.

Each pentagon retains area at least $F/\sqrt5$. Indeed for its five consecutive vertices $v_i$ put $t_i=\tau_{v_i}/q$. Then $\sum_i t_i^2\le 2$. To see this, maximize the convex function $\sum_i t_i^2$ at an extreme point of $t_i\ge0$, $t_i+t_{i+1}\le1$ with cyclic indices. If a coordinate vanishes, pair the remaining four along two edges. Otherwise all five adjacent constraints must be tight, giving $t_i=1/2$. Thus the area remaining is at least $F-2a_p q^2=F/\sqrt5$.

Every vertex belongs to two central decagons, each counted for two opposite pentagons. The loss of section area in each decagon is $c_p\tau_v^2$ at $v$, with $c_p=\cot(\pi/10)$, by cutting a regular decagon radially. The corresponding triangles have disjoint interiors, so these losses add. Using $1/(A-x)-1/A\ge x/A^2$, we get a contribution at least
\[
 \frac{4F c_p}{\sqrt5 A^2}\sum_v\tau_v^2=\frac4{25}\sum_v\tau_v^2.
\]
All other section corrections are nonnegative since $K\subset P$. This proves the assertion, including cases of contact by continuity.
\end{proof}

\subsection*{An exact example}
When only the two opposite vertices in the first coordinate direction are cut, let their common depth be $\tau$, $0\le\tau\le q$, as in the proof of Theorem~\ref{thm}. The only original sections whose areas change are the hexagons and decagons through this pair, since all other section vertices satisfy $|x_1|\le\vp-q$. None of the faces corresponding to the affected sections is trimmed. Each of the two hexagons loses $\sqrt3\,\tau^2$ per vertex. Hence
\begin{align*}
 J(K_\tau)-J(P)={}&
 2\left(\frac{8\sqrt5}{5}-\frac{56}{15}\right)\tau^2
 +4F\left(\frac1{A-2c_p\tau^2}-\frac1A\right)\\
 &\quad+4F_t\left(\frac1{B-2\sqrt3\,\tau^2}-\frac1B\right)\\
 ={}&\left(\frac{164\sqrt5}{75}-\frac{196}{45}\right)\tau^2+O(\tau^4).
\end{align*}
The coefficient is $.53397975\ldots$. The exact expression is increasing for $0<\tau\le q$ since all coefficients of higher powers of $\tau^2$ are positive.

\end{document}